\documentclass[11pt]{amsart}
\usepackage[a4paper,margin=26mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hidelinks]{hyperref}
\usepackage{enumitem}
\setlist{itemsep=3pt,topsep=4pt}
\allowdisplaybreaks
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\R}{\mathbb R}

\newcommand{\cf}{\mathcal N}
\newcommand{\dF}{d_F}
\newcommand{\dd}{\mathfrak d}
\newcommand{\SPD}{\operatorname{SPD}}
\newcommand{\op}{\mathrm{op}}

\title[Gaussian free-shear Fourier geodesics]{Gaussian Free-Shear Geodesics and Fourier Contact Thresholds}
\author{Alexandr Martinevski}
\address{Independent Researcher, Lithuania}
\email{math@a-martinevski.com}
\thanks{ORCID: 0009-0000-4230-4414.}
\thanks{DOI: \href{https://doi.org/10.5281/zenodo.23406555}{10.5281/zenodo.23406555}.}
\date{16 October 2026}
\hypersetup{pdfauthor={Alexandr Martinevski},pdftitle={Gaussian Free-Shear Geodesics and Fourier Contact Thresholds},pdfsubject={DOI: 10.5281/zenodo.23406555},pdfkeywords={Gaussian shear; Fourier geometry; threshold; optimal control}}
\begin{document}
\begin{abstract}
For the intrinsic Fourier length metric on Gaussian probability laws, we study a genuinely coupled two-dimensional family where correlation shear changes both the covariance and the mean. An exact mixed tangent formula reveals flat directions of the Fourier speed. Small nontrivial shears preserve the scalar geodesic length, and a Gaussian channel produces a finite global plateau whose threshold is characterized by a one-dimensional convex control problem. We give a complete absolutely continuous formulation of this reduction and an analytic asymptotic expansion of the threshold through its fifth-order coefficient. A scalar support-flow equation and an optimality-gap identity expose the frequency-contact mechanism. The result concerns intrinsic Gaussian paths, not a dependence measure comparing a joint law to a product of its marginals.
\end{abstract}
\maketitle
\section{Why an irreducible two-dimensional question remains}
For a Gaussian law $N(\mu,A)$, let $D_d$ be the intrinsic length metric obtained from $\sup_t|\varphi_P(t)-\varphi_Q(t)|$, with paths constrained to remain within nondegenerate Gaussians. The scalar reference geodesic is derived below in Lemma~\ref{lem:scalarself}, so the Fourier-length arguments in this article are self-contained. A diagonal-coordinate comparison alone does not resolve a shear that couples the covariance and the mean directions; the non-reducibility of our endpoint family is proved directly from its covariance and mean displacement below.

The question is therefore not whether a small perturbation of a covariance matrix changes a Fourier distance in the usual sense. Rather, we ask whether a \emph{finite change in a cross-covariance} can be transported along a Gaussian geodesic with no increase in intrinsic length. It can: the extra motion is invisible to the maximizing frequency over a nontrivial interval of shears. The dependence functional based on joint-versus-product characteristic functions~\cite{Daniusis2022,Daniusis2025} and its Gaussian example in~\cite{MartinevskiP07} do not identify this intrinsic path-length threshold. The geometry is also distinct from Fisher--Rao~\cite{Lawson2023} and from classical covariance-only Thompson geometry~\cite{Mostajeran2024,Thompson1963,LemmensRoelands2015}. General extremal equations on homogeneous Finsler half-planes are part of the established sub-Finsler theory~\cite{Ardentov2021}; the results here concern the special Gaussian Fourier cone and its exact free-shear threshold. Fourier-based probability metrics have a separate history in kinetic theory~\cite{Gabetta1995}; their weighted Fourier differences do not supply the present Gaussian intrinsic geodesics. Beyond that interval, a new global frequency becomes active.

The mechanism has three layers. First, a sharp tangent identity exhibits flatness. Second, equality in the projected one-dimensional distance forces the second mean and covariance components into a constrained lift; the full infinite family of frequency inequalities is essential, as a Hessian condition is not sufficient. Third, the optimal control admits a support-flow duality, while a feasible contact construction and a matching rigidity bound yield the fifth-order asymptotic coefficient. This paper provides analytic arguments for these claims and keeps separate the still open problem of global active-frequency classification.

\section{Main phenomenon, principal conclusions, and proof strategy}
The endpoint family considered throughout is
\begin{equation}\label{eq:overviewpair}
 P=N(0,I_2),\qquad
 Q_b=N\!\left(\binom{a}{ab/2},
 \begin{pmatrix}1&b\\b&1+b^2\end{pmatrix}\right),\qquad a>0.
\end{equation}
Although the first marginal of $Q_b$ is always $N(a,1)$, varying $b$ changes both the cross-covariance and the second mean. It is therefore not a passive product problem. Indeed, whenever $b\ne0$ the displacement sees both relative covariance eigenspaces, as proved in Theorem~\ref{thm:irreducible}.

\paragraph{A nontrivial exact plateau.}
Theorem~\ref{thm:plateau} proves that there is a finite positive threshold $b_c(a)$ such that
\[
 D_2(P,Q_b)=\mathfrak d(a)\quad (|b|\le b_c(a)),
 \qquad D_2(P,Q_b)>\mathfrak d(a)\quad(|b|>b_c(a)).
\]
Here $\mathfrak d(a)$ is the intrinsic length of the scalar first marginal. Thus ``free shear'' means that moving the covariance and second mean adds \emph{no length beyond the unavoidable first-marginal transport}; it does not mean either motion is independently free.

\paragraph{A projection bound that is not sharp.}
Writing $a=2u(1+u^2)/\sqrt{1-u^4}$, Theorem~\ref{thm:proj} proves $b_c(a)\le2u(a)$ by varying a one-dimensional projection direction. The bound is strictly larger than the true threshold (Theorem~\ref{thm:strict}). In fact, the fifth-order theorem~\ref{thm:main} says
\[
 \boxed{b_c(a)=a-\frac{a^3}{4}+\frac{21}{160}a^5+o(a^5)},
 \qquad 2u(a)-b_c(a)=\frac{a^5}{40}+o(a^5).
\]
The $a^5/40$ gap measures the first scale at which the full two-dimensional frequency geometry distinguishes the true threshold from all information captured by the elementary projection obstruction.

\paragraph{Why a full-frequency argument is unavoidable.}
The projected scalar contact frequencies remain stationary under certain shear velocities, and their Hessian may stay negative semidefinite. These are only \emph{necessary} local conditions for remaining global Fourier maximizers. The distinguishing mechanism is the higher-order contact of the frequency objective, controlled by Lemma~\ref{lem:FourierContact}. A convex family of absolutely continuous controls describes exactly those Gaussian lifts that preserve scalar length (Theorem~\ref{thm:control}); the fifth-order coefficient comes from an explicit feasible path and a matching rigidity/deficit inequality.

\paragraph{How to read the proofs.}
Sections below first derive the local flat tangent norm and construct shortest lifted paths, then show the existence of a finite plateau. The control equivalence is proved before extracting the fifth-order asymptotic. Finally a support-function flow provides a separate, non-enumerative optimality principle and proves a strict ceiling for the limiting shear. The support duality is a standard variational mechanism; its distinctive role here is that the local control body is defined by the \emph{entire} Gaussian Fourier supremum.

\section{Fourier lengths and the scalar reference path}
For $A\in\SPD_d$ and a tangent pair $(v,H)$, the Fourier speed is
\begin{equation}\label{eq:tangent}
\mathcal N_A(v,H)=\sup_{t\in\R^d} e^{-t^TAt/2}\sqrt{(t^Tv)^2+\tfrac14(t^THt)^2}.
\end{equation}
For Gaussian paths the length is the integral of this norm by Lemma~\ref{lem:banachlength}; affine changes of coordinates preserve the length, while coordinate projections do not increase it. Write
$\mathfrak d(a)=D_1(N(0,1),N(a,1))$. Its scalar geodesic between equal endpoint standard deviations has a unique apex and is described by
\begin{equation}\label{eq:scalar}
\begin{aligned}
y(w)&=Y e^{-w^2/2}\sqrt{1-w^4}, & |x-a/2|&=Yw(1+w^2)e^{-w^2/2},\\
Y^{-1}&=e^{-u^2/2}\sqrt{1-u^4}, & a&=\frac{2u(1+u^2)}{\sqrt{1-u^4}},\quad 0<u<1.
\end{aligned}
\end{equation}
This parametrization is used for endpoint equality, not as an assertion that an arbitrary multivariate minimizer is scalar.

\begin{lemma}[Fourier embedding and the length of Gaussian AC paths]\label{lem:banachlength}
On the parameter manifold $\R^d\times\SPD_d$, the map
\[\Phi(\mu,A)(t)=\exp(it^T\mu-\tfrac12t^TAt)\]
into the real Banach space underlying $C_b(\R^d;\mathbb C)$ is continuously Fr\'echet differentiable, with
\[D\Phi_{(\mu,A)}(v,H)(t)=\Phi(\mu,A)(t)
 \big(it^Tv-\tfrac12t^THt\big).
\]
Every locally absolutely continuous parameter curve has $d_F$-length
$\int\mathcal N_{A_s}(\dot\mu_s,\dot A_s)\,ds$. In addition, the intrinsic length metric defined with piecewise-$C^1$ Gaussian curves agrees with the AC-path length infimum.
\end{lemma}
\begin{proof}
On any compact parameter set with $A\succeq cI$, all first- and second-order parameter derivatives of $\Phi$ are bounded in the sup norm by a polynomial in $\|t\|$ times $e^{-c\|t\|^2/2}$, uniformly in the parameters. Taylor's formula with integral remainder therefore proves Fr\'echet differentiability and continuity of the derivative in $C_b$. At almost every parameter time where $\gamma$ is differentiable, the pointwise Banach-space chain rule gives the metric derivative $\|D\Phi_{\gamma}\dot\gamma\|_\infty=\mathcal N_A$; this does not require a Radon--Nikod\'ym property of $C_b$. Integrating the metric derivative gives the arc length. On compact coordinate charts the tangent expression is a continuous positive norm, uniformly equivalent to the Euclidean norm. For an AC curve, derivatives of polygonal interpolants along a refining sequence of partitions converge to the original derivative in $L^1$. Uniform continuity of the tangent norm on the compact chart and these $L^1$ bounds imply convergence of lengths; sufficiently fine interpolation preserves positive definiteness. Thus the infima over AC and piecewise-smooth Gaussian paths coincide, by standard length-space arguments~\cite{BBI}.
\end{proof}

\begin{lemma}[Scalar reference geodesic and its global rigidity]\label{lem:scalarself}
For $a>0$, the curve in \eqref{eq:scalar}, completed by its two symmetric
branches, is the unique minimizing scalar Gaussian Fourier geodesic from
$N(0,1)$ to $N(a,1)$, up to increasing reparametrization. In particular, the
first marginal of every Gaussian path between $P$ and $Q_b$ has length at least
$\mathfrak d(a)$, with equality only when it traverses this scalar curve.
\end{lemma}
\begin{proof}
Writing a scalar Gaussian as $N(x,y^2)$, $y>0$, the Fourier tangent norm is
\[
 F(x,y;\dot x,\dot y)=\frac1y\max_{1\le q\le2}
 e^{-q/2}\sqrt{q\dot x^2+q^2\dot y^2}.
\]
To verify the claimed Finsler regularity rather than assume it, set $v=(v_x,v_y)$ and write
\[
 n(v)^2=\max_{1\le q\le2}e^{-q}(qv_x^2+q^2v_y^2).
\]
For $v_xv_y\ne0$ the maximizing $q\in(1,2)$ is unique, since the stationary equation
\[
 (1-q)v_x^2+q(2-q)v_y^2=0
\]
has exactly one root there. At $v_y=0$ it is $q=1$, and at $v_x=0$ it is $q=2$; the implicit equation extends the optimizer smoothly through either axis as an analytic function of the squared local slope. Hence $n(v)^2$ is smooth for $v\ne0$. Every quadratic form in the maximum is bounded below by $2e^{-2}|v|^2$, so $n(v)^2-2e^{-2}|v|^2$ is convex; smoothness implies the fundamental tensor $\frac12D^2n^2\succeq2e^{-2}I$. This establishes strong convexity. The same formula bounds $n(v)$ above and below by fixed multiples of $|v|$. Thus $F=n(\dot x,\dot y)/y$ is bi-Lipschitz equivalent as a length norm to the complete hyperbolic metric $\sqrt{\dot x^2+\dot y^2}/y$. The resulting proper length space has a minimizing curve, which is smooth by standard strongly convex Finsler geodesic regularity~\cite{BBI,BaoChernShen}. Conservation of horizontal momentum and the corresponding extremal equations are instances of the known homogeneous convex-control theory~\cite{Ardentov2021}; the explicit Gaussian Fourier norm and the global endpoint uniqueness below are specific to this problem.
Translation invariance of $x$ conserves horizontal momentum. Its sign is the
sign of $\dot x$ and it cannot vanish for endpoints whose locations differ,
so every minimizing curve is strictly monotone in $x$. With
$p=dy/dx$, its Beltrami integral is
\[
 \frac{n_v(1,p)}{y}=k>0,\qquad
 n(1,p)^2=\max_{1\le q\le2}e^{-q}(q+q^2p^2).
\]
At every point with $p=0$, the Euler--Lagrange equation yields
$y''=-1/y<0$. Hence there is exactly one interior maximum of $y$:
the equality of endpoint heights forces at least one critical point,
and two strict maxima would require another critical point between them.
The radial critical equation gives
$p^2=(q-1)/(q(2-q))$. With $w=\sqrt{q-1}$, the Beltrami integral at the
apex of height $Y$ yields
\[
 y=Y e^{-w^2/2}\sqrt{1-w^4},\qquad
 |x-a/2|=Yw(1+w^2)e^{-w^2/2}.
\]
Both endpoints have height one, hence the same endpoint value $u$ and
$Y^{-1}=e^{-u^2/2}\sqrt{1-u^4}$. Therefore
$a=2u(1+u^2)/\sqrt{1-u^4}$, strictly increasing from zero to infinity
for $u\in(0,1)$. The boundary conditions fix one and only one such
curve. Since every minimizer must satisfy these equations, the exhibited
curve is the unique global minimizer. The argument also establishes the
projection equality criterion needed below without assuming any higher-
dimensional minimizing path is scalar.
\end{proof}

\section{Local shear geometry and isometric lifts}
Before treating finite endpoints, we separate the differential question from
the length-minimization question. A transverse tangent vector may be invisible
to the global Fourier maximum while the first marginal still moves along its
unique scalar minimizing geodesic. The first lemmas identify precisely when
this happens; the lift construction then turns such infinitesimal freedom
into genuine Gaussian paths without increasing intrinsic length.

\begin{theorem}[The sharp shear threshold]\label{thm:tangent}
For \(a>0\), \(k\in\R\), \(v=ae_1\), and \(K=k(e_1e_2^T+e_2e_1^T)\),
\begin{equation}\label{eq:sharp}
\boxed{\cf_{I_2}(v,K)=
\begin{cases}
 a/\sqrt e,& |k|\le a,\\
 |k|\exp\!\left(-1+\dfrac{a^2}{2k^2}\right),&|k|>a.
\end{cases}}
\end{equation}
The same formula is valid in dimension \(d\ge2\) with \(v=ae\), \(\|e\|=1\), \(K=ez^T+ze^T\), \(z\perp e\), and \(|k|=\|z\|\).
\end{theorem}
\begin{proof}
Write \(t=\sqrt q(\cos\theta,\sin\theta)\), \(q\ge0\), and \(s=\sin^2\theta\). From \eqref{eq:tangent}, the squared expression is
\[
 f(q,s)=e^{-q}q(1-s)(a^2+qk^2s),\qquad 0\le s\le1.
\]
Maximizing this concave quadratic over \(s\) yields
\[
 \max_s f(q,s)=
 \begin{cases}
 a^2q e^{-q},&qk^2\le a^2,\\[2pt]
 \dfrac{e^{-q}(a^2+qk^2)^2}{4k^2},&qk^2>a^2.
 \end{cases}
\]
If \(|k|\le a\), the first branch has maximum \(a^2/e\) at \(q=1\). The second branch, starting at \(q\ge a^2/k^2\ge1\), is nonincreasing because the logarithmic derivative has numerator \(2k^2-a^2-qk^2\le0\). Thus the overall maximum is \(a^2/e\). If \(|k|>a\), the second branch reaches its unique maximum at \(q_*=2-a^2/k^2\in(1,2)\), with value \(k^2 e^{-2+a^2/k^2}\), dominating the first branch. Taking square roots proves \eqref{eq:sharp}. In the general-dimensional assertion, the maximizing orthogonal frequency component may be taken parallel to \(z\), so no extra dimension is relevant.
\end{proof}
\begin{corollary}[Flat faces of the Gaussian tangent norm]\label{cor:flat}
For every \(d\ge2\), the full location--covariance Fourier tangent norm fails strict convexity. In \eqref{eq:sharp}, different values \(k\in[-a,a]\) have the same norm \(a/\sqrt e\), including their midpoint.
\end{corollary}
\begin{proof}
For fixed $a>0$, Theorem~\ref{thm:tangent} assigns the identical
value $a/\sqrt e$ to the entire nontrivial segment of tangent vectors
$(ae_1,k(e_1e_2^T+e_2e_1^T))$ with $|k|\le a$. Choosing two distinct
points on this segment shows that their midpoint does not satisfy the
strict norm-convexity inequality. Embedding the first two coordinates
proves the assertion in every dimension $d\ge2$.
\end{proof}

\begin{proposition}[Failure of an eigen-coordinate maximum]\label{prop:coord}
Suppose \(v=(v_1,v_2)\) with \(v_1v_2\ne0\) and \(H=\operatorname{diag}(h_1,h_2)\). Let \(F_i\) be the scalar tangent norm of the \(i\)-th coordinate. Then
\[
 \cf_{I_2}(v,H)>\max\{F_1,F_2\}.
\]
Consequently, for all sufficiently small \(\epsilon>0\), the intrinsic distance from \(N(0,I_2)\) to \(N(\epsilon v,I_2+\epsilon H)\) is strictly larger than the maximum of the two coordinatewise scalar intrinsic distances.
\end{proposition}
\begin{proof}
At a positive radial maximizer \(r\) for the frequency direction \(e_1\), consider the squared objective along \(u(\theta)=(\cos\theta,\sin\theta)\) with the radius fixed at \(r\). Its derivative at \(\theta=0\) equals \(2r^2e^{-r^2}v_1v_2\ne0\); the covariance contribution has derivative zero there because \(H\) is diagonal. A slight rotation in the appropriate direction strictly improves the value beyond \(F_1\). The same argument applies at \(e_2\). The final assertion follows from the local metric differential
\(D(P,P+\epsilon(v,H))=\epsilon\cf_I(v,H)+o(\epsilon)\), of the continuous finite-dimensional length norm. The claim concerns coordinate projections only, not the supremum over all one-dimensional projections.
\end{proof}

\paragraph{A closed-form witness.}
For \(v=(1,1)\) and \(H=\operatorname{diag}(1,-1)\), rotate to the mean direction
\(e=(1,1)/\sqrt2\). Theorem \ref{thm:tangent} gives the exact full norm
\(\sqrt{2/e}\approx0.857763885\). In either covariance eigenline, the
radial optimum is \(q=\sqrt5-1\), and the scalar tangent norm is
\(\sqrt{\frac{1+\sqrt5}{2}e^{-(\sqrt5-1)}}\approx0.685622512\).
The strict coupling gap is analytic, not a numerical artifact.

\subsection{A scalar-geodesic contact identity}
Fix \(a>0\), and let \((x,y(x))\), \(0\le x\le a\), be the scalar minimizing geodesic from \(N(0,1)\) to \(N(a,1)\), parametrized by the increasing location coordinate. Set \(p(x)=y'(x)\), and let \(q(x)\in[1,2]\) uniquely maximize
\[
 e^{-q}(q+q^2p(x)^2).
\]
\begin{lemma}[Contact identity]\label{lem:contact}
For every \(x\in[0,a]\),
\begin{equation}\label{eq:contact}
 x-\frac a2=-q(x)y(x)y'(x).
\end{equation}
\end{lemma}
\begin{proof}
From the explicit scalar geodesic, with parameter \(w\in[0,u(a)]\) and some \(Y>1\),
\begin{align*}
 y&=Y e^{-w^2/2}\sqrt{1-w^4},\\
 x-a/2&=\pm Yw(1+w^2)e^{-w^2/2},\\
 p&=\mp w/\sqrt{1-w^4},\qquad q=1+w^2.
\end{align*}
Multiplying \(qyp\) yields \(- (x-a/2)\). The formula extends continuously through the apex \(w=0\).
\end{proof}

\subsection{Uniform isometric shear lifts}
\begin{lemma}[A stable exposed Fourier frequency]\label{lem:stable}
There is \(\delta_0(a)>0\) such that for all \(x\in[0,a]\) and all \(|\delta|\le\delta_0(a)\),
\begin{equation}\label{eq:lift-norm}
 \cf_{\operatorname{diag}(y^2,1)}
 \left(\binom{1}{\delta(x-a/2)},
 \begin{pmatrix}2yy'&\delta y^2\\\delta y^2&0\end{pmatrix}\right)
 =\frac1y\sqrt{e^{-q}(q+q^2(y')^2)}.
\end{equation}
All functions on the right are evaluated at \(x\).
\end{lemma}
\begin{proof}
Put \(p=y'(x)\) and \(c=x-a/2\). The squared expression in \eqref{eq:tangent} is
\begin{equation}\label{eq:objective}
 G_{x,\delta}(s,t)=e^{-y^2s^2-t^2}\left[(s+\delta ct)^2+(yp s^2+\delta y^2 st)^2\right].
\end{equation}
At \(\delta=0\), precisely \((s,t)=(\pm r,0)\), \(r=\sqrt q/y>0\), are global maximizers. Indeed, the scalar radial maximizer is unique and strict, and a nonzero transverse frequency decreases the factor \(e^{-t^2}\). The Hessian is negative definite at these points: the \(s\)-second derivative is strictly negative by the radial critical-point equation, the \(t\)-second derivative is \(-2G_{x,0}(\pm r,0)<0\), and the mixed derivative vanishes.

For every \(\delta\), the values at \((\pm r,0)\) remain the same, and \(\partial_sG=0\) there. In the transverse direction,
\[
 \partial_tG_{x,\delta}(\pm r,0)
 =2\delta(\pm r)e^{-q}[c+r^2y^3p]
 =2\delta(\pm r)e^{-q}[c+qyp]=0,
\]
by Lemma \ref{lem:contact}. Hence those points stay \emph{exactly stationary} for every \(\delta\).

As \(x\) ranges over the compact interval, \(y,p,q,r\) vary continuously, the unperturbed maxima remain uniformly nondegenerate, and the Gaussian tails in \eqref{eq:objective} are uniformly controlled for bounded \(\delta\). By a uniform compactness argument, the two contact points remain strict local maxima and all points outside their neighborhoods remain below their common value for sufficiently small \(|\delta|\), with the smallness bound independent of \(x\). They therefore remain global maximizers. Evaluation at \((r,0)\) gives \eqref{eq:lift-norm}.
\end{proof}

\begin{theorem}[Exact irreducible two-dimensional endpoint family]\label{thm:irreducible}
For every fixed \(a>0\), there exists \(b_0(a)>0\) such that for every \(0<|b|<b_0(a)\),
\begin{equation}\label{eq:irreducible}
\boxed{D_2\left(N(0,I_2),
 N\left(\binom a{ab/2},\begin{pmatrix}1&b\\b&1+b^2\end{pmatrix}\right)\right)=\dd(a).}
\end{equation}
The two endpoint covariance eigenvalues are distinct and the location displacement meets both eigenspaces nontrivially, so the relative-covariance Krylov rank equals two.
\end{theorem}
\begin{proof}
Choose \(\beta\in C^1([0,a])\), with \(\beta(0)=0\), \(\beta(a)=b\), and \(\|\beta'\|_\infty\le\delta_0(a)\); for instance \(\beta(x)=bx/a\), with \(|b|<a\delta_0(a)\). Define
\begin{align}
 \mu_\beta(x)&=\binom{x}{\beta(x)(x-a/2)},\\
 A_\beta(x)&=\begin{pmatrix}y(x)^2&\beta(x)y(x)^2\\
 \beta(x)y(x)^2&1+\beta(x)^2y(x)^2\end{pmatrix}.
\end{align}
This is SPD, since it is \(T_\beta\operatorname{diag}(y^2,1)T_\beta^T\) with \(T_\beta=\bigl(\begin{smallmatrix}1&0\\\beta&1\end{smallmatrix}\bigr)\). Its endpoints are the pair in \eqref{eq:irreducible}. At a fixed \(x\), apply the \emph{instantaneous fixed} affine map \(T_\beta^{-1}\) to the tangent. It becomes
\[
 v'=\binom{1}{\beta'(x)(x-a/2)},\qquad
 H'=\begin{pmatrix}2yy'&\beta'(x)y^2\\\beta'(x)y^2&0\end{pmatrix}.
\]
Lemma \ref{lem:stable} shows that the full tangent speed equals exactly the scalar speed. Consequently the lifted path has length \(\dd(a)\). The first-coordinate projection of any joining path has intrinsic length at least \(\dd(a)\), giving the reverse inequality.

For irreducibility set \(M_b=\bigl(\begin{smallmatrix}1&b\\b&1+b^2\end{smallmatrix}\bigr)\) and \(v_b=(a,ab/2)^T\). For every \(b\ne0\), the eigenvalues of \(M_b\) are distinct and
\[
 \det[v_b,M_bv_b]=a^2b\left(1+\frac{b^2}{4}\right)\ne0.
\]
Hence \(v_b\) is not an eigenvector, and the minimal invariant Krylov subspace is \(\R^2\).
\end{proof}

\begin{corollary}[Nonuniqueness in a spectrally irreducible pair]\label{cor:nonuniq}
For every sufficiently small fixed \(0<|b|<b_0(a)\), the pair in Theorem \ref{thm:irreducible} has infinitely many distinct shortest Gaussian curves.
\end{corollary}
\begin{proof}
Choose \(b\) with \(|b|/a<\delta_0(a)\). Then for all sufficiently small \(\eta\),
\(\beta_\eta(x)=bx/a+\eta\sin(2\pi x/a)\)
has the same endpoint values and \(\|\beta_\eta'\|_\infty<\delta_0(a)\). All the resulting lifted curves are shortest by the proof of Theorem \ref{thm:irreducible}, but are distinct because their intermediate cross-covariances differ.
\end{proof}

\subsection{Why irreducibility matters}
At $b=0$ the endpoint covariance equals $I_2$, and the distance is $\mathfrak d(a)$ by projection and a scalar lift. For a small nonzero $b$, the endpoint covariance
\[
 M_b=\begin{pmatrix}1&b\\b&1+b^2\end{pmatrix}
\]
is still positive definite ($\det M_b=1$), but its two eigenvalues are distinct. The mean displacement $v_b=a(1,b/2)^T$ is not an eigenvector, since
\[
 \det[v_b,M_bv_b]=a^2b\left(1+\frac{b^2}{4}\right)\ne0.
\]
Thus the minimal invariant subspace generated by the displacement and the relative covariance matrix is the whole two-dimensional space; the plateau cannot be explained by ignoring an orthogonal coordinate. It is produced by a family of \emph{isometric shear lifts} whose maximizing Fourier frequencies remain at the scalar contact points (Lemma~\ref{lem:stable}). Varying the interior shear profile while fixing its endpoints also generates nonuniqueness of shortest paths (Corollary~\ref{cor:nonuniq}).

The relation to familiar distances is instructive. The covariance-only Thompson cost of going from $I_2$ to $M_b$ is $\frac2e\operatorname{arsinh}(|b|/2)>0$ for $b\ne0$. Yet the combined motion may cost no more than $\mathfrak d(a)$, because that covariance variation can run concurrently with the mean transport. The Gaussian channel used in Theorem~\ref{thm:plateau} then orders the endpoints by shear magnitude and proves that the equality set is an interval. Nothing here claims that the \emph{direct} sup-Fourier distance itself is constant on that interval.

\section{From explicit lifts to the global plateau}
Local norm flatness alone does not imply that an arbitrary finite shear is
free. Here a Gaussian-channel contraction turns the explicit shortest lifts
into an interval of endpoint parameters, and an obstruction beyond that
interval shows the threshold is finite. We then examine why endpoint
projections give only a necessary bound, before characterizing every equality
lift by a single control problem with \emph{all} Fourier frequencies retained.
\begin{theorem}[Channel monotonicity and a critical shear]\label{thm:plateau}
With the endpoint family in Theorem \ref{thm:irreducible}, define
\(f_a(b)=D_2(N(0,I_2),Q_b)\). There exists \(b_c(a)\in(0,\infty)\) such that
\begin{equation}\label{eq:plateau}
 f_a(b)=\dd(a)\quad\text{for }|b|\le b_c(a),\qquad
 f_a(b)>\dd(a)\quad\text{for }|b|>b_c(a).
\end{equation}
Moreover,
\begin{equation}\label{eq:barrier}
 0<b_c(a)\le2\sinh\!\left(\frac{e\dd(a)}{2}\right).
\end{equation}
No elementary closed form for the threshold is asserted.
\end{theorem}
\begin{proof}
Reflection of coordinate two makes \(f_a\) even. For \(0\le\rho\le1\) consider the Gaussian channel
\[
 (X_1,X_2)\mapsto(X_1,\rho X_2+\sqrt{1-\rho^2}Z),\qquad Z\sim N(0,1)\text{ independent}.
\]
It fixes \(N(0,I_2)\) and sends \(Q_b\) to \(Q_{\rho b}\). The characteristic function of the output equals
\[
 \varphi_P(t_1,\rho t_2)e^{-(1-\rho^2)t_2^2/2}.
\]
Thus this channel is \(1\)-Lipschitz for \(\dF\), and applying it to every point of any Gaussian path also contracts Gaussian intrinsic path length. Hence \(f_a(\rho b)\le f_a(b)\). Theorem \ref{thm:irreducible} supplies an initial nontrivial interval on which \(f_a=\dd(a)\), while \(f_a\ge\dd(a)\) follows from first-coordinate projection.

The covariance-only Thompson lower bound gives
\[
 f_a(b)\ge\frac1e d_T(I_2,M_b)
 =\frac2e\operatorname{arsinh}(|b|/2)\to\infty.
\]
The last equality follows because \(\det M_b=1\) and its eigenvalues are \(\exp(\pm2\operatorname{arsinh}(|b|/2))\). Finally, the intrinsic metric is continuous in the Gaussian parameters by local equivalence of norms. Thus the monotone equality set is a closed interval \([-b_c(a),b_c(a)]\) with \(0<b_c(a)<\infty\). Comparing the covariance lower bound with \(\dd(a)\) yields \eqref{eq:barrier}.
\end{proof}

\paragraph{The endpoint family and notation.}
\begin{equation}\label{eq:pq}
 P=N(0,I_2),\qquad Q_b=N\left(\binom{a}{ab/2},\begin{pmatrix}1&b\\ b&1+b^2\end{pmatrix}\right),\quad a>0,
\end{equation}
and $\dd(a)=D_1(N(0,1),N(a,1))$. The small-shear construction and the Gaussian channel give a finite $b_c(a)>0$ for which $D_2(P,Q_b)=\dd(a)$ precisely when $|b|\le b_c(a)$. Set
\begin{equation}\label{eq:u}
 a=\frac{2u(1+u^2)}{\sqrt{1-u^4}},\quad
 u(a)^2=\frac{2a^2}{a^2+4+\sqrt{a^4+24a^2+16}},\quad 0<u<1.
\end{equation}
The scalar minimizing geodesic has standard deviation $y(x)$, horizontal coordinate $x\in[0,a]$, and variables
\begin{equation}\label{eq:r3identity}
 p=y'(x),\quad q(p)\in[1,2),\qquad x-a/2=-q(p)y(x)p(x).
\end{equation}
Scalar uniqueness is established in Lemma~\ref{lem:scalarself}; affine invariance follows directly from the Fourier definition, and the required compactness of bounded-length Gaussian curves is proved in Theorem~\ref{thm:control}.

\subsection{Why projections do not determine the sharp threshold}

\begin{lemma}[Local analyticity of the scalar endpoint distance]\label{lem:scalaranalytic}
Fix $a>0$. The function $(m,y)\mapsto D_1(N(0,1),N(m,y^2))$ is real analytic in a neighborhood of $(a,1)$.
\end{lemma}
\begin{proof}
For a scalar minimizing curve with a strict interior apex $Y>\max\{1,y\}$, put $w_0=H^{-1}(1/Y)$ and $w_1=H^{-1}(y/Y)$, where $H(w)=e^{-w^2/2}\sqrt{1-w^4}$ as in \eqref{eq:scalar}. The endpoint equation is
\[
 m=Y\big[X(w_0)+X(w_1)\big],\qquad
 X(w)=w(1+w^2)e^{-w^2/2}.
\]
At $(m,y)=(a,1)$ the scalar minimizer has $Y>1$, so $w_i>0$ and all functions are analytic. Differentiating the right side with respect to $Y$ at fixed endpoint heights gives
$e^{-w_0^2/2}(w_0+w_0^{-1})+e^{-w_1^2/2}(w_1+w_1^{-1})>0$.
The analytic implicit-function theorem gives an analytic apex $Y(m,y)$. It remains to exclude one-sided scalar minimizers, rather than merely invoke continuity. The momentum argument and classification of critical heights in Lemma~\ref{lem:scalarself} apply to unequal endpoint heights as well; only the equal-height conclusion that an interior apex must exist changes. For a one-sided extremal with apex $Y\ge\max\{1,y\}$ outside the open connecting arc, its horizontal displacement is
\[
 m_{\mathrm{one}}(Y)=Y\lvert X(w_0)-X(w_1)\rvert,
 \qquad H(w_0)=1/Y,\quad H(w_1)=y/Y.
\]
Differentiation at fixed heights gives
\[
 \frac{d}{dY}\bigl(YX(w_i)\bigr)=\varphi(w_i),\qquad
 \varphi(w)=e^{-w^2/2}(w+w^{-1}),\qquad
 \varphi'(w)=-e^{-w^2/2}(w^2+w^{-2})<0.
\]
As the larger endpoint height corresponds to the smaller $w_i$, the one-sided displacement is decreasing in $Y$. Its maximum therefore occurs at $Y=\max\{1,y\}$ and equals
\[
 \Theta(y)=\begin{cases}
 X(H^{-1}(y)),&0<y\le1,\\
 yX(H^{-1}(1/y)),&y\ge1.
 \end{cases}
\]
Since $H(w)=1-\frac12w^2+O(w^4)$ and $X(w)=w+O(w^3)$, this satisfies
$\Theta(y)=\sqrt{2\lvert y-1\rvert}\,(1+o(1))$ as $y\to1$.
In particular, for $m$ near fixed $a>0$ the one-sided branch cannot minimize. For a two-sided branch the apex displacement $Y[X(w_0)+X(w_1)]$ has derivative $\varphi(w_0)+\varphi(w_1)>0$ for every $Y>\max\{1,y\}$, so the apex is globally unique. Its length is the analytic sum
\[
 \int_0^{w_0}R(s)n(s)\,ds+\int_0^{w_1}R(s)n(s)\,ds,
\]
where $R,n$ are given in \eqref{eq:params}. This proves analyticity near $(a,1)$.
\end{proof}

\begin{theorem}[Oblique projection obstruction]\label{thm:proj}
For any $a>0$, $b_c(a)\le2u(a)<2$. More precisely, if $|b|>2u(a)$, an oblique one-dimensional projection of the endpoints in \eqref{eq:pq} has intrinsic Fourier distance greater than $\dd(a)$.
\end{theorem}
\begin{proof}
The projected law in direction $(\cos\theta,\sin\theta)$ has endpoint mean $m_\theta=a(\cos\theta+\tfrac b2\sin\theta)$ and endpoint standard deviation
$\sigma_\theta=((\cos\theta+b\sin\theta)^2+\sin^2\theta)^{1/2}$.
By Lemma~\ref{lem:scalaranalytic}, the distance below is $C^2$ for $\theta$ near zero. Let $F(\theta)=D_1(N(0,1),N(m_\theta,\sigma_\theta^2))$ and $G(m,\ell)=D_1(N(0,1),N(m,e^{2\ell}))$. Put $E(M,\ell)=G(Me^{\ell/2},\ell)$. Affine invariance and endpoint exchange give $E(M,\ell)=E(M,-\ell)$. At $\ell=0$, with $k=\dd'(a)$,
\[
G_m=k,\quad G_\ell=-\frac a2k,\quad G_{m\ell}=-\frac12(k+ak'),\quad G_{\ell\ell}=\frac a4k+\frac{a^2}4k'+E_{\ell\ell}(a,0).
\]
To compute the remaining derivative, consider symmetrically scaled scalar endpoint heights $e^{-\ell/2},e^{\ell/2}$. Their scalar apex parameters $u_0,u_1$ satisfy $u_0=u_1=u$ and $u_0'=-u_1'=1/(2T(u))$ at $\ell=0$, where
\[
H(w)=e^{-w^2/2}\sqrt{1-w^4},\quad Z(w)=1+2w^2-w^4,\quad T(w)=-H'(w)/H(w)=\frac{wZ(w)}{1-w^4}.
\]
The absolute vertical endpoint momentum for variations of logarithmic height equals
$J(w)=w(1+w^2)e^{-(1+w^2)/2}$, by the scalar tangent norm and its first-variation formula. Therefore
\[
E_\ell=\frac12(J(u_0)-J(u_1)),\quad
E_{\ell\ell}(a,0)=\frac{J'(u)}{2T(u)}
=\frac{1-u^4}{2u}e^{-(1+u^2)/2}.
\]
At $\theta=0$, $m'=ab/2$, $m''=-a$, $\ell'=b$, $\ell''=-b^2$. The chain rule cancels $k'$ and yields
\begin{equation}\label{eq:projectionhess}
F'(0)=0,\qquad F''(0)=\frac{(1+u^2)e^{-(1+u^2)/2}}{2u}(b^2-4u^2).
\end{equation}
If $|b|>2u$, the second derivative is strictly positive, so an arbitrarily nearby projection has $F(\theta)>F(0)=\dd(a)$. Projection contraction finishes the proof.
\end{proof}

\subsection{Rigidity of equality lifts}
\begin{lemma}[Rigidity of equality lifts]\label{lem:lift}
Every absolutely continuous Gaussian minimizing path between \eqref{eq:pq} having total length $\dd(a)$ can be parameterized by the scalar minimizing location $x$ and written
\begin{equation}\label{eq:lift}
 \mu(x)=\binom{x}{\beta(x)(x-a/2)},\qquad
 A(x)=\begin{pmatrix} y(x)^2&\beta(x)y(x)^2\\
 \beta(x)y(x)^2&k(x)+\beta(x)^2y(x)^2\end{pmatrix},
\end{equation}
where $\beta(0)=0$, $\beta(a)=b$, $k(0)=k(a)=1$ and $k>0$. Conversely, \eqref{eq:lift} is isometric exactly when the pointwise condition \eqref{eq:psi} holds almost everywhere.
\end{lemma}
\begin{proof}
Projection contraction forces the first-coordinate path to be the unique scalar minimizing curve, up to reparameterization. Write a general second mean coordinate $m$, and parameterize its covariance by a regression coefficient $\beta=A_{12}/y^2$ and Schur complement $k=A_{22}-\beta^2y^2>0$. After instantaneous unshearing and whitening, let
\[
 h=y^2\beta'/\sqrt{k},\quad l=yk'/(2k),\quad s=y(m'-\beta)/\sqrt{k}.
\]
The whitened squared Fourier tangent expression, multiplied by $y^2$, becomes
$e^{-z^2-t^2}[(z+st)^2+(pz^2+hzt+lt^2)^2]$. Since the full and projected speeds coincide, the scalar contact frequency $(\sqrt{q},0)$ is a full maximizing frequency. Stationarity in $t$ implies $s+qph=0$, hence $m'-\beta=-qyp\,\beta'=(x-a/2)\beta'$. Integration and initial conditions give $m=\beta(x-a/2)$. The norm equality condition is exactly
\begin{equation}\label{eq:psi}
\Psi_{p}(h,l)^2:=\sup_{z,t\in\R}e^{-z^2-t^2}
\big[(z-qph t)^2+(pz^2+hzt+lt^2)^2\big]
= n_p^2,\qquad n_p^2=e^{-q}\frac q{2-q}.
\end{equation}
The reverse implication follows by direct substitution into the tangent length formula \eqref{eq:tangent}.
\end{proof}

\subsection{The full-frequency convex-control problem}
On each half of the scalar geodesic, use $w\in[0,u]$, increasing from the apex to the endpoint, and define
\begin{equation}\label{eq:params}
 q=1+w^2,\quad p_+=\frac w{\sqrt{1-w^4}},\quad
 Z=1+2w^2-w^4,\quad R=\frac Z{\sqrt{1-w^4}},\quad
 n=\sqrt{\frac{q e^{-q}}{2-q}}.
\end{equation}
Let $g(w)=\sqrt{k}/y>0$ and let $j(w)\ge0$ be a nonnegative density of oriented shear change on each half. The direction of the physical shear is handled separately by reflecting the second Gaussian coordinate; the individual regression profiles need not be described as monotone in the original $x$-coordinate. Both halves yield the same admissibility constraint, equivalent to the inequality for all $z,t\in\R$:
\begin{equation}\label{eq:cone}
\left\|\begin{pmatrix}
 gz-\dfrac{qp_+}{R}jt\\[2pt]
 gp_+(z^2+t^2)+\dfrac jRzt-\dfrac{g'}R t^2
\end{pmatrix}\right\|_2\le gn\,e^{(z^2+t^2)/2}.
\end{equation}
For each fixed $(w,z,t)$, this is a second-order cone constraint in $(g,j,g')$, i.e., convex. Define
\begin{equation}\label{eq:optim}
\begin{split}
 B(u)=\sup\Big\{\int_0^u j(w)\,dw:\quad
 &g\in AC([0,u]),\quad j\in L^1(0,u),\quad g(u)=1,\\
 &g>0,\quad j\ge0,\quad
 \eqref{eq:cone}\text{ holds a.e. in }w\text{ for all }(z,t)\in\R^2\Big\}.
\end{split}
\end{equation}
\begin{theorem}[The full shear plateau and the control value]\label{thm:control}
Let $a>0$, let $u=u(a)$, and let $B(u)$ be defined over the absolutely continuous admissible class in \eqref{eq:optim}. Then the supremum is attained and
\begin{equation}\label{eq:exactcontrol}
\boxed{\ b_c(a)=2B(u).\ }
\end{equation}
The entire equality plateau in the original intrinsic metric defined using piecewise-$C^1$ Gaussian paths is the interval $[-2B(u),2B(u)]$.
\end{theorem}
\begin{proof}
We first work with absolutely continuous Gaussian paths. On a compact set of positive-definite parameters the Fourier speed in \eqref{eq:tangent} is a continuous, uniformly equivalent norm. A polygonal approximation of any absolutely continuous parameter curve preserves positive definiteness for sufficiently fine partitions and converges in length, so the piecewise-$C^1$ and absolutely continuous classes have the same infimum.

A length-bounded family of connecting Gaussian paths stays in a compact parameter set. Indeed, the covariance speed dominates $e^{-1}\|A^{-1/2}\dot A A^{-1/2}\|_{\op}$, bounding covariance eigenvalues above and below by Thompson distance. Under the resulting bound on covariances, the mean speed controls mean displacement. Reparametrization by Fourier arclength, Arzel\`a--Ascoli compactness and lower semicontinuity of the integral of a convex tangent norm give an absolutely continuous minimizer.

Suppose this minimizer has the same length as its first-coordinate projection. The latter must be the unique scalar geodesic from Lemma~\ref{lem:scalarself}; its location $x$ is strictly monotone and serves as a parameter. Write the second mean as $m$ and the covariance in regression--Schur coordinates as
\[
 A(x)=\begin{pmatrix}y^2&\beta y^2\\\beta y^2&k+\beta^2y^2\end{pmatrix},\qquad k>0.
\]
Equality of tangent speeds implies that the first-coordinate maximizing frequency is also a maximizer of the full quadratic Fourier expression. Transverse stationarity gives
$m_x-\beta=-qyp\,\beta_x=(x-a/2)\beta_x$ almost everywhere, hence $m(x)=\beta(x)(x-a/2)$ by integration and the initial conditions. On either half of \eqref{eq:scalar}, the change of variables
$g=\sqrt{k}/y$ and a signed rate of regression variation yields exactly \eqref{eq:cone}; the opposite half has the same cone after reflecting the transverse frequency. As \eqref{eq:cone} is invariant under reversing the signed rate, each half contributes at most $B(u)$. This proves necessity of $|b|\le2B(u)$.

For sufficiency and attainment, substitution $(z,t)=(0,1)$ in \eqref{eq:cone}, followed by $(z,t)=(1,1),(-1,1)$, yields on each fixed $[0,u]$ bounds
\[
 |g'|\le R(p+\sqrt e\,n)g,\qquad |j|\le eRn g.
\]
With $g(u)=1$ these give $e^{-K_uu}\le g\le e^{K_uu}$ and uniform $W^{1,\infty}$ and $L^\infty$ bounds on $g$ and $j$. Hence admissible pairs are compact with $g$ converging uniformly and $(g',j)$ weak-* in $L^\infty$ along a subsequence. Every inequality in \eqref{eq:cone} is convex and weak-* closed when tested against nonnegative functions; a countable dense family of frequencies recovers all frequencies by continuity. The objective $\int_0^u j$ is weak-* continuous. Thus a maximizer exists, and the estimate yields a strictly positive apex trace $g(0)$.

Given an optimal pair with $I=\int_0^u j$, define on the left scalar half $\beta_L(w)=\int_w^u j(s)\,ds$ and on the right half $\beta_R(w)=I+\int_0^w j(s)\,ds$. They meet at the apex, and the endpoint shear is $2I$. Set $k=y^2g^2$ and $m=\beta(x)(x-a/2)$. The reconstructed covariance is positive definite with the required endpoint parameters, and \eqref{eq:cone} ensures that its Fourier speed equals the scalar speed almost everywhere. Approximation by polygonal positive-definite Gaussian curves preserves the limiting length. Finally, for every $0\le\theta\le1$, the full-frequency constraint is preserved by replacing $j$ with $\theta j$ while keeping $g$ fixed: the constraint is invariant under $j\mapsto-j$ after $t\mapsto-t$, so its convexity also admits the convex combination $\theta j$ of $j$ and $-j$. The restriction $j\ge0$ is maintained for $\theta\ge0$. This fills the nonnegative endpoint-shear interval $[0,2I]$; reflection of the second coordinate gives the negative interval. For an endpoint beyond it, equality of full and projected distances would contradict the preceding necessary bound.
\end{proof}
\section{Strictness and the exact small-translation threshold}
The elementary projection obstruction suggests an upper barrier for the
shear, but it does not locate the true boundary. The Fourier contact at a
scalar geodesic admits a locally flat Hessian while a higher-order oblique
frequency still breaks equality. This distinguishes the genuine plateau from
its relaxation. We first show the strict gap, then compute the first order at
which the two thresholds differ.

\begin{theorem}[Strict shear gap]\label{thm:strict}
For every $a>0$, the shear plateau threshold satisfies
\begin{equation}\label{eq:strict}
\boxed{0<b_c(a)<2u(a)<2.}
\end{equation}
\end{theorem}
\begin{proof}
The positive lower bound is the exact small-shear lift. It remains to prove that equality cannot occur in Theorem \ref{thm:proj}.

At the contact frequency $(z,t)=(\sqrt q,0)$, the squared expression in \eqref{eq:psi} must have negative semidefinite Hessian. Its determinant condition, after substituting $p_+^2=(q-1)/(q(2-q))$, is
\begin{equation}\label{eq:hess}
 h^2\le\frac{1+w^4}{Z}\big(1-2lp_+(1-w^2)\big).
\end{equation}
With $h=j/(gR)$, $l=p_+-g'/(gR)$, and $\zeta=g^2$, this is equivalent to
\begin{equation}\label{eq:diff}
 j(w)^2\le A(w)\zeta(w)+B_0(w)\zeta'(w),\quad
 A=\frac{Z(1+w^4)}{(1+w^2)^2},\quad B_0=\frac{w(1+w^4)}{1+w^2}.
\end{equation}
Define
\[
\rho(w)=\frac{(1+w^2)^2e^{-w^2/2}}{1+w^4},\quad
 X(w)=w(1+w^2)e^{-w^2/2}.
\]
Direct differentiation gives $\rho B_0=X$, $\rho A=X'$, and
\begin{equation}\label{eq:weightintegral}
\int_0^u\rho(w)^{-1}\,dw=\frac{u^2}{X(u)}.
\end{equation}
Integrating \eqref{eq:diff} against $\rho$ and using $g(u)=1$, finite $g(0)$ and $X(0)=0$, we find
\[
\int_0^u\rho j^2\,dw\le[X\zeta]_0^u=X(u).
\]
Weighted Cauchy--Schwarz and \eqref{eq:weightintegral} imply
\begin{equation}\label{eq:halfupper}
\left|\int_0^u j(w)dw\right|^2
\le\left(\int_0^u\rho j^2\right)\left(\int_0^u\rho^{-1}\right)\le u^2.
\end{equation}
Suppose $b_c=2u$. Since the shear plateau endpoint is attained, a minimizing lift exists. Both halves of that lift would saturate \eqref{eq:halfupper}. On either half, equality in Cauchy--Schwarz forces $j=C\rho^{-1}$, where $C=X(u)/u=(1+u^2)e^{-u^2/2}$. Equality in the integrated differential estimate then implies
\[
[Xg^2]'=\rho j^2=C^2\rho^{-1},\qquad
 g(w)=C\frac{w}{X(w)}=C\frac{e^{w^2/2}}{1+w^2}.
\]
Consequently the only possible pointwise parameters are
\begin{equation}\label{eq:rigid}
 h_*(w)=\frac{(1+w^4)\sqrt{1-w^4}}{(1+w^2)Z},\quad
 l_*(w)=\frac{2w}{Z\sqrt{1-w^4}}.
\end{equation}
However, for any $w\in(0,u)$ let $p=p_+(w)$, $q=1+w^2$ and consider
\[
\Phi_w(z,t)=e^{-z^2-t^2}[(z-qph_*t)^2+(pz^2+h_*zt+l_*t^2)^2].
\]
Along $z=\sqrt q+\lambda t$, with $\lambda=w(1-w^2)/Z$, direct Taylor expansion gives
\begin{equation}\label{eq:cubic}
 e^q\Phi_w(\sqrt q+\lambda t,t)=\frac{q}{2-q}
 +\underbrace{\frac{4w(1-w^2)^2(3-w^2)(1+w^2)^{5/2}}{3Z^3}}_{>0}\,t^3
 +O_w(t^4).
\end{equation}
To make the cubic coefficient directly reproducible, set $z_0=\sqrt q$,
$c=qph_*$, $\lambda=w(1-w^2)/Z$, and write
\[
 \alpha=\lambda-c,\quad \beta=z_0(2p\lambda+h_*),\quad
 \gamma=p\lambda^2+h_*\lambda+l_*,\qquad
 K=2z_0\lambda,\quad T=1+\lambda^2.
\]
Then the polynomial factor of $e^q\Phi_w(z_0+\lambda t,t)$ is
$P_0+P_1t+P_2t^2+P_3t^3+\gamma^2t^4$, where
\[
\begin{aligned}
P_0&=q+p^2q^2,&P_1&=2z_0\alpha+2pq\beta,\\
P_2&=\alpha^2+\beta^2+2pq\gamma,&P_3&=2\beta\gamma.
\end{aligned}
\]
Multiplying by $\exp(-Kt-Tt^2)$, its cubic coefficient is exactly
\[
 P_3-KP_2+\left(\frac{K^2}{2}-T\right)P_1
       +\left(KT-\frac{K^3}{6}\right)P_0.
\]
Substitution of \eqref{eq:rigid} and the above $\lambda$ gives the
positive coefficient displayed in \eqref{eq:cubic}. This is an
identity of elementary rational functions and $\sqrt{1+w^2}$, not a
numerical extrapolation.
For arbitrarily small positive $t$, the right side is strictly above its value at the alleged maximizing contact frequency $(\sqrt q,0)$. This contradicts \eqref{eq:psi}. Hence $b=2u$ is impossible. Since the threshold is attained, we conclude $b_c<2u$, proving \eqref{eq:strict}.
\end{proof}

\subsection{First-order behavior and its limitations}
\begin{theorem}[Leading small-translation behavior]\label{thm:small}
\begin{equation}\label{eq:small}
\lim_{a\downarrow0}\frac{b_c(a)}a=1.
\end{equation}
\end{theorem}
\begin{proof}
The upper estimate gives $b_c\le2u<a$ with $2u/a\to1$. Fix any $c\in(0,1)$. In the isometric lift constructed above take $\beta(x)=cx$ and $k\equiv1$ (so the total shear is $b=ca$). The effective $h(x)=c\,y(x)^2\to c$, $p(x)\to0$ uniformly as $a\downarrow0$. At $p=0$, the tangent threshold theorem proves that for $|h|=c<1$ the only Fourier maximizing frequencies are the nondegenerate first-coordinate contacts. They persist exactly for all sufficiently small $a$ because the transverse stationarity identity \eqref{eq:r3identity} remains valid and the maxima are uniformly isolated. The full lift therefore retains scalar speed, implying $b_c(a)\ge ca$. Let $c\uparrow1$.
\end{proof}
The explicit \emph{upper-bound function} has series $2u(a)=a-a^3/4+5a^5/32+O(a^7)$; this does not establish the cubic coefficient of the unknown $b_c(a)$.

\subsection{The fifth-order coefficient: a full-frequency rigidity problem}
The elementary projection bound above and the strict inequality do not determine the first difference between $b_c(a)$ and $2u(a)$. The full-frequency contact yields a sharply constrained small-translation optimization.

\paragraph{Why the fifth-order term is geometrically natural.}
The Hessian of the Fourier objective yields a weighted inequality, which in turn gives the exact nonnegative deficit $u^2-M^2=\kappa_u(E+V)$ below. This separates two distinct losses: the slack $E$ in the contact inequality and the $L^2$ variance $V$ of the control against its weighted ideal profile. A feasible full-Fourier construction shows that the leading loss need not exceed $2u^5/5$. The reverse inequality requires more: one must exclude sequences of controls that nearly saturate the Hessian condition but violate the global Fourier maximum through oblique frequencies. The weak rigidity lemma does exactly this after normalization. Its final conclusion pins down the only possible second-order profile; the coefficient $21/160$ then follows by matching the two bounds. The proof retains the full infinite family of frequency inequalities and does not use interval or enumeration certificates.

\begin{theorem}[Fifth-order asymptotics of the shear plateau]\label{thm:main}
As $a\downarrow0$,
\[
\lim_{u\downarrow0}\frac{2u-b_c(a(u))}{u^5}=\frac45,
\qquad
\boxed{\ b_c(a)=a-\frac{a^3}{4}+\frac{21}{160}a^5+o(a^5).\ }
\]
\end{theorem}
The transverse Hessian inequality \eqref{eq:hess}, expressed in $(g,j)$, has the form
\[
 j^2\le A(w)g^2+B_0(w)(g^2)',\quad
 A(w)=\frac{Z(w)(1+w^4)}{(1+w^2)^2},\quad
 B_0(w)=\frac{w(1+w^4)}{1+w^2}.
\]
Put
\[
\rho(w)=\frac{(1+w^2)^2e^{-w^2/2}}{1+w^4},\quad
X(w)=w(1+w^2)e^{-w^2/2},\quad
\kappa_u=\int_0^u\rho^{-1}dw=\frac{u^2}{X(u)}.
\]
Direct differentiation gives $\rho A=X'$ and $\rho B_0=X$. For an admissible $(g,j)$ set
\[
M=\int_0^u j,\quad
 e(w)=(Xg^2)'-\rho j^2\ge0,\quad E=\int_0^u e,\quad
 V=\int_0^u\rho\left(j-\frac{M}{\kappa_u\rho}\right)^2dw.
\]
\begin{lemma}[Exact nonnegative deficit]\label{lem:deficit}
\begin{equation}\label{eq:deficit}
\boxed{\ u^2-M^2=\kappa_u(E+V),\qquad E,V\ge0.\ }
\end{equation}
\end{lemma}
\begin{proof}
The Hessian inequality gives $(Xg^2)'\ge\rho j^2$; the endpoint condition $g(u)=1$ and $X(0)=0$ give $X(u)=E+\int\rho j^2$. Complete the weighted square to write $\int\rho j^2=V+M^2/\kappa_u$, then use $X(u)\kappa_u=u^2$.
\end{proof}
\subsection{Constructing the lower bound}

\begin{lemma}[Full-frequency contact]\label{lem:FourierContact}
Put
\[
 h_{\mathrm{ct}}(w)=\sqrt{\frac{1+w^4}{1+2w^2-w^4}},
 \qquad h_K(w)=h_{\mathrm{ct}}(w)-\kappa_0 w^6,\quad\kappa_0>\frac{64}{9}.
\]
There is $\varepsilon>0$ such that, whenever $0\le w\le\varepsilon$,
\[
\sup_{z,t}\exp(-z^2-t^2)
 \left[(z-qph_Kt)^2+(pz^2+h_Kzt)^2\right]
 =\frac{qe^{-q}}{2-q}=n^2.
\]
\end{lemma}
\begin{proof}
At $w=0$ the left objective reduces to $e^{-z^2-t^2}z^2(1+t^2)$,
whose only maxima are $(\pm1,0)$, with a global gap elsewhere and uniform
Gaussian tails. The points $(\pm\sqrt q,0)$ remain stationary for all
$w$ and $h$ because the transverse mean coefficient is $-qph$.
Near each contact, the $z$-second derivative is strictly negative, uniformly
for small $w$ and $t$. Hence the analytic implicit-function theorem determines
a unique longitudinal maximizer $z=z_w(t)$, and after multiplying by $e^q$
the difference between its objective value and the scalar contact value is
\[
 t^2\bigl[\mathcal A(w)+\mathcal B(w)t+\mathcal C(w,t)t^2\bigr].
\]
The factor $t^2$ is exact: the contact value and first transverse derivative
are unchanged. Put $\chi=(1+w^4)/(1+2w^2-w^4)$. Direct differentiation
of the original, untruncated Gaussian expression gives the \emph{exact} Hessian coefficient
\[
 \mathcal A(w)=\frac{1+w^2}{1-w^2}
 \left(\frac{h_K(w)^2}{\chi(w)}-1\right),
\]
while differentiating the analytic longitudinal maximizer yields
\[
 \mathcal B(w)=-\frac{16}{3}w^3+O(w^5),\qquad
 \mathcal C(w,t)=-\frac12+o(1)\quad\text{as }(w,t)\to(0,0).
\]
For reproducibility, write
$f(z,t)=e^{q-z^2-t^2}[(z-qph_Kt)^2+(pz^2+h_Kzt)^2]$,
$z_0=\sqrt q$, and denote partial derivatives at $(z_0,0)$ by subscripts. Since $f_z=f_t=0$ and $f_{zz}<0$, the coefficient $z_1$ in the optimizing longitudinal frequency $z_w(t)=z_0+z_1t+O(t^2)$ is
\[
 z_1=-\frac{f_{zt}}{f_{zz}}=w-w^3+O(w^5).
\]
The exact cubic coefficient of the optimized value is
\[
 \mathcal B=\frac16\left(f_{ttt}+3f_{ztt}z_1+
 3f_{zzt}z_1^2+f_{zzz}z_1^3\right)
 =-\frac{16}{3}w^3+O(w^5).
\]
The terms containing the second longitudinal displacement cancel by stationarity $f_{zt}+f_{zz}z_1=0$. All derivatives here are of the displayed elementary analytic function; expanding $p=w/\sqrt{1-w^4}$ and $h_K=h_{\mathrm{ct}}+O(w^6)$ verifies the stated orders without numerical fitting. At $w=0$, the longitudinal maximum is attained at $z=\pm1$, with optimized value $(1+t^2)e^{-t^2}=1-t^4/2+O(t^6)$, so $\mathcal C(0,0)=-1/2$.
The last convergence is uniform in a fixed sufficiently small contact neighborhood. In particular,
$\mathcal A(w)=-2\kappa_0w^6+O(w^8)$.
The limiting leading transverse polynomial, after writing $t=w^3\tau$,
is
\[
 -2\kappa_0-\frac{16}{3}\tau-\frac12\tau^2
 =-\left(2\kappa_0-\frac{128}{9}\right)
  -\frac12\left(\tau+\frac{16}{3}\right)^2.
\]
Thus the natural contact threshold is $\kappa_0>64/9$, rather than a
coarse auxiliary constant. To organize the global and local estimates without circular choices, fix $\kappa_0>64/9$ first. At $w=0$, choose disjoint neighborhoods of the two contacts where the analytic longitudinal maximum is unique and its negative quartic coefficient stays uniformly separated from zero; next choose a sufficiently large frequency ball so that the Gaussian tail is uniformly below the contact value for $w$ near zero. Compactness gives a strict gap on the remaining part of that ball. Only after these neighborhoods and the global gap are fixed, choose $\eta>0$ so small that
\[
 2\kappa_0-\eta>
 \frac{(16/3+\eta)^2}{4(1/2-\eta)}.
\]
For all sufficiently small $w\ge0$ and $|t|$, analyticity gives
\[
 \mathcal A\le-(2\kappa_0-\eta)w^6,\quad
 |\mathcal B|\le(16/3+\eta)w^3,\quad
 \mathcal C\le-(1/2-\eta).
\]
Completing the square in $t$ proves
$\mathcal A+\mathcal B t+\mathcal C t^2\le0$
uniformly for both signs of $t$.
Finally shrink the allowed $w$-interval so that the local analytic coefficient estimates hold inside both preselected contact neighborhoods while the previously established strict compact and Gaussian-tail gaps persist outside them. The negative quartic deals with $w=0$, parity deals with the opposite contact, and completing the square controls every transverse sign within the contact neighborhoods. This establishes the claimed global frequency inequality without selecting the constants in a circular order.
\end{proof}

\begin{lemma}[A sharp admissible shear]\label{lem:lower}
For all sufficiently small $u>0$ there is an explicit full Gaussian path
of length exactly $\dd(a(u))$ with endpoint shear
\[b_K(u)=2H(u)\int_0^u\frac{X'(w)h_K(w)}{H(w)^2}\,dw
 =2u-\frac45u^5+O(u^7).\]
Consequently $B(u)\ge u-\frac25u^5+O(u^7)$.
\end{lemma}
\begin{proof}
On the scalar geodesic set $k\equiv1$ and
$\beta'(x)=h_K(w(x))/y(x)^2$, and set
$m=\beta(x)(x-a/2)$. Whitening the corresponding Gaussian tangent
gives the parameters $h=h_K$, $l=0$ in Lemma \ref{lem:FourierContact}; its full
speed therefore equals the scalar speed, pointwise. The endpoint shear
is the displayed integral, accounting for the two symmetric halves.
An explicit convergent Taylor expansion gives
\[
 2H(u)\int_0^u\frac{X'h_{\mathrm{ct}}}{H^2}dw
 =2u-\frac45u^5+\frac{24}{35}u^7+O(u^9),
\]
and replacing $h_{\mathrm{ct}}$ by the actual feasible profile
$h_K=h_{\mathrm{ct}}-\kappa_0w^6$ changes the coefficient of $u^7$
by $-2\kappa_0/7$. The seventh-order coefficient of the uncorrected
contact profile therefore is not an asymptotic coefficient of the
actual shear threshold.
\end{proof}

\subsection{The matching upper bound through weak rigidity}
\begin{lemma}[Weak rigidity of near-optimizers]\label{lem:rigidity}
Suppose $u_n\downarrow0$ and $(g_n,j_n)$ are admissible with
$M_n=\int_0^{u_n}j_n\ge u_n-Cu_n^5$ for a fixed $C$. Put
\[
 J_n(s)=\frac{j_n(u_ns)-1}{u_n^2},\qquad
 f_n(s)=\frac{g_n(u_ns)-1}{u_n^2},\qquad 0<s\le1.
\]
Then $J_n$ converges weakly, after extraction, in $L^2(0,1)$ to
\[J_0(s)=\frac{3s^2-1}{2}.\]
All possible weak cluster points coincide.
\end{lemma}
\begin{proof}
By Lemma \ref{lem:deficit}, $E_n+V_n=O(u_n^5)$.
Also, uniformly for $s\in[0,1]$,
\[\frac{M_n}{\kappa_{u_n}\rho(u_ns)}
=1+u_n^2\frac{1-3s^2}{2}+O(u_n^4).\]
Thus the $J_n$ are bounded in $L^2(0,1)$ and have a weak limit $J$.
The cone at $z=0,t=1$ implies $|g_n'|\le C_0g_n$,
so $g_n$ are bounded above and below since $g_n(u_n)=1$.
From $(Xg_n^2)'=\rho j_n^2+e_n$, $E_n=O(u_n^5)$, and
\[
 X(u_ns)=u_ns+\tfrac12u_n^3s^3+O(u_n^5),\quad
 \rho(u_ns)=1+\tfrac32u_n^2s^2+O(u_n^4),
\]
we obtain a quantitative a priori bound before invoking compactness. Write $\varepsilon=u_n$ and integrate the exact identity to get
\[
 X(\varepsilon s)g_n(\varepsilon s)^2
 =\varepsilon\int_0^s\rho(\varepsilon r)
 \bigl(1+\varepsilon^2J_n(r)\bigr)^2\,dr
 +\int_0^{\varepsilon s}e_n(w)\,dw.
\]
The expansions above, the $L^2$ bound on $J_n$, and $0\le E_n=O(\varepsilon^5)$ imply for each $\delta>0$
\[
 \sup_{\delta\le s\le1}
 \frac{|g_n(\varepsilon s)^2-1|}{\varepsilon^2}
 \le C_\delta\bigl(1+\|J_n\|_2+\varepsilon^2\|J_n\|_2^2\bigr).
\]
Since $g_n$ is uniformly positive, this proves
$\|f_n\|_{L^\infty([\delta,1])}\le C_\delta$.
Keeping the leading terms in the same identity then yields, uniformly on $[\delta,1]$,
\[s f_n(s)=\int_0^sJ_n(r)dr+O_\delta(u_n^2).\]
Weak $L^2$ compactness and compactness of the integral operator show
$f_n\to f$ uniformly on $[\delta,1]$, where
\[ f(s)=s^{-1}\int_0^sJ(r)dr,\qquad
 J=f+sf'\text{ a.e.},\quad f(1)=0. \label{eq:flimit}\]
Differentiating the exact identity for $Xg_n^2$ furthermore gives
on every $[\delta,1]$,
\[
 f_n'(s)=\frac{J_n(s)-f_n(s)}s+
 \frac{e_n(u_ns)}{2u_n^2s}+r_n(s),
\]
where $\|r_n\|_{L^1}\to0$, and the second term has $L^1$ norm at most
$C_\delta E_n/u_n^3=O(u_n^2)$. Hence $f_n'$ has the distributional
limit $f'$ and bounded $L^1$ norms away from zero.

It remains to use the full, not merely Hessian, constraint.
Fix arbitrary $T\in\R$, write $w=u_ns$, and choose the frequencies
\[
 t=u_nT,\qquad
 z=1+u_n^2\left(\frac{s^2}{2}+sT\right).
\]
In the whitened objective let $h=j/(gR)$ and $l=p-g'/(gR)$.
Taylor expansion of the \emph{exact} Fourier inequality, after
subtracting its scalar contact value $q/(2-q)$, yields on $[\delta,1]$
\begin{equation}\label{eq:normalform}
T^2\left[2(J_n-f_n-sf_n')+2(s-f_n')T-\frac{T^2}{2}\right]
+\mathrm{rem}_n(s,T)\le0,
\end{equation}
where $\|\mathrm{rem}_n\|_{L^1([\delta,1])}\to0$.
For an explicit coefficient calculation, put $\varepsilon=u_n$, $A=s^2/2+sT$ and $H_2=J_n-f_n-2s^2$. The required leading substitutions are
\[
 p=\varepsilon s+O(\varepsilon^5),\quad
 h=1+\varepsilon^2H_2+\cdots,\quad
 l=\varepsilon(s-f_n')+\cdots.
\]
For $z=1+\varepsilon^2A$ and $t=\varepsilon T$, the two components of the whitened Fourier objective and its exponent expand as
\[
\begin{aligned}
 z-qph t&=1+\tfrac12\varepsilon^2s^2
        -\varepsilon^4sT(J_n-f_n-s^2)+\cdots,\\
 pz^2+hzt+lt^2&=\varepsilon(s+T)
       +\varepsilon^3\bigl[2sA+T(A+H_2)+(s-f_n')T^2\bigr]+\cdots,\\
 q-z^2-t^2&=-\varepsilon^2(2sT+T^2)-\varepsilon^4A^2.
\end{aligned}
\]
Squaring the first two expressions, multiplying by $e^{q-z^2-t^2}$ and subtracting the scalar contact value $q/(2-q)$ cancels the $\varepsilon^0$ and $\varepsilon^2$ terms. The exact coefficient of $\varepsilon^4$ is
\[
 T^2\bigl[2(J_n-f_n-sf_n')+2(s-f_n')T-\tfrac12T^2\bigr],
\]
which gives \eqref{eq:normalform} after division by $\varepsilon^4$. These are polynomial coefficient identities, not an appeal to numerical or symbolic certificates. For the nonuniform controls, the remainders are controlled using bounded $\|J_n\|_2$,
bounded $\|f_n\|_\infty$ on $[\delta,1]$,
bounded $\int|f_n'|$, and
$|f_n'|\le C_\delta/u_n$: in particular
$u_n^2\int(f_n')^2\le C_\delta u_n\int|f_n'|\to0$.
Every nonlinear term has an additional vanishing factor, even if
$f_n'$ is not pointwise bounded independently of $n$. To see the
uniformity, use the \emph{exact} substitutions, with $\varepsilon=u_n$,
\[
\begin{aligned}
 g(\varepsilon s)&=1+\varepsilon^2f_n(s), &
 j(\varepsilon s)&=1+\varepsilon^2J_n(s),\\
 h&=\frac{1+\varepsilon^2J_n}{(1+\varepsilon^2f_n)R(\varepsilon s)}, &
 l&=p(\varepsilon s)-\frac{\varepsilon f_n'}{(1+\varepsilon^2f_n)R(\varepsilon s)}.
\end{aligned}
\]
For fixed $T$ and $s\in[\delta,1]$, all denominators are uniformly
bounded away from zero because $f_n$ is uniformly bounded on that
interval. The exact squared Fourier objective is quadratic in $(h,l)$,
and its exponential factor depends only on the chosen frequencies
$z=1+\varepsilon^2(s^2/2+sT)$ and $t=\varepsilon T$.
Consequently, Taylor's formula in $\varepsilon$, with no expansion in
$J_n$ or $f_n'$, bounds the normalized remainder pointwise by
\[
 |\mathrm{rem}_n(s,T)|\le C_{\delta,T}\varepsilon^2
       \bigl(1+|J_n(s)|^2+|f_n'(s)|^2\bigr).
\]
This is also verified directly by separating the two squared polynomial
terms in the exact Fourier expression: the coefficient of
$\varepsilon^4$ is precisely the normal form in
\eqref{eq:normalform}, the lower even-order coefficients cancel against
the scalar contact value, and all higher coefficients have the stated
quadratic bound. Odd powers cancel since simultaneously changing
$\varepsilon$ to $-\varepsilon$ reverses both $p,l,t$ but leaves the
squared objective unchanged.
Thus
\[
 \|\mathrm{rem}_n(\cdot,T)\|_{L^1([\delta,1])}
 \le C_{\delta,T}\varepsilon^2
 \bigl(1+\|J_n\|_{L^2}^2+\|f_n'\|_{L^2([\delta,1])}^2\bigr)\to0,
\]
since $\|J_n\|_2=O(1)$,
$\|f_n'\|_{L^1([\delta,1])}=O_\delta(1)$ and
$\|f_n'\|_{L^\infty([\delta,1])}=O_\delta(\varepsilon^{-1})$.
No pointwise convergence of $f_n'$ is used. The same formula holds for
both signs of every fixed $T\in\mathbb R$, which is essential in passing
to the limiting inequality.

Multiply \eqref{eq:normalform} by a nonnegative test function, integrate,
and pass weakly to the limit. By \eqref{eq:flimit}, the first term
$J-f-sf'$ vanishes. For each rational $T$ we obtain
\[2(s-f')T-\tfrac12T^2\le0\quad\text{a.e.}\]
Sending $T\to0$ through both signs shows $f'=s$ a.e. Therefore
\[f(s)=\frac{s^2-1}{2},\qquad
 J(s)=f+sf'=\frac{3s^2-1}{2}.\]
As $\delta>0$ is arbitrary, this holds on all $(0,1)$, proving rigidity.
\end{proof}

\begin{lemma}[Sharp fifth-order deficit]\label{lem:upper}
For the convex-control optimum,
\[\liminf_{u\downarrow0}\frac{u-B(u)}{u^5}\ge\frac25.\]
\end{lemma}
\begin{proof}
It suffices to consider near-maximizers with $M=u+O(u^5)$,
possible by Lemma \ref{lem:lower}. In the notation of
Lemma \ref{lem:rigidity}, write
\[J_*(s)=\frac{1-3s^2}{2},\qquad
\frac{M/\kappa_u}{\rho(us)}=1+u^2J_*(s)+O(u^4).\]
By weak rigidity,
\[\frac{j(us)-(M/\kappa_u)\rho(us)^{-1}}{u^2}
\rightharpoonup J_0-J_*=3s^2-1\quad\text{in }L^2(0,1).\]
Lower semicontinuity of its norm and $\rho(us)\to1$ yield
\[
\liminf_{u\downarrow0}\frac{V}{u^5}
\ge\int_0^1(3s^2-1)^2ds=\frac45.
\]
Using the exact identity \eqref{eq:deficit} and
$\kappa_u/u\to1$, $M/u\to1$ gives
\[
\liminf\frac{u-M}{u^5}
=\liminf\frac{\kappa_u(E+V)}{(u+M)u^5}
\ge\frac12\cdot\frac45=\frac25.
\]
Taking a near-maximizing sequence proves the assertion.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:main}]
Lemmas \ref{lem:lower} and \ref{lem:upper} give
$B(u)=u-\frac25u^5+o(u^5)$.
By the exact geometric reduction \eqref{eq:optim},
$b_c(a(u))=2u-\frac45u^5+o(u^5)$.
Finally,
\[
2u(a)=a-\frac{a^3}{4}+\frac{5a^5}{32}+O(a^7),
\quad u(a)^5=\frac{a^5}{32}+O(a^7),
\]
which yields $5/32-(4/5)/32=21/160$.
\end{proof}

\subsection{An analytic example: a free shear and a detected shear}
The fifth-order theorem can be used to exhibit shears whose behavior cannot
be decided from the elementary projection upper bound alone. For small
$a>0$, let
\[
 b_-(a)=a-\frac{a^3}{4}+\frac{a^5}{8},\qquad
 b_+(a)=a-\frac{a^3}{4}+\frac{9a^5}{64}.
\]
Because $\tfrac18<\tfrac{21}{160}<\tfrac9{64}<\tfrac5{32}$,
Theorem~\ref{thm:main} and the expansion of $2u(a)$ show that, for all
sufficiently small $a>0$,
\[
 0<b_-(a)<b_c(a)<b_+(a)<2u(a).
\]
It follows from Theorem~\ref{thm:plateau} that
$D_2(P,Q_{b_-(a)})=\dd(a)$ whereas
$D_2(P,Q_{b_+(a)})>\dd(a)$. Both endpoint shears remain below the
simpler projection obstruction $2u(a)$; their different length behavior is
detected only by the full Fourier-cone analysis. This is an analytic
example, not a numerical illustration or a new asymptotic theorem.

\section{Support-flow geometry and global consequences}
The variational proof above identifies the exact fifth-order behavior near
zero. To understand the threshold away from that regime we now use the
support function of the same full-frequency admissible set. This change of
viewpoint leads to a scalar flow for the critical shear, global monotonicity,
and a strict upper bound on its large-translation limit. It does not replace
the weak-rigidity proof that established the fifth-order coefficient.

For $0\le w\le u<1$, put
\[
q=1+w^2,\quad p=\frac{w}{\sqrt{1-w^4}},\quad
R=\frac{1+2w^2-w^4}{\sqrt{1-w^4}},\quad
n=\sqrt{\frac{qe^{-q}}{2-q}}.
\]
Define
\begin{equation}\label{eq:K}
K_w=\left\{(h,l)\in[0,\infty)\times\R:\ 
\sup_{z,t\in\R} e^{-(z^2+t^2)/2}
\left\|\binom{z-qph t}{pz^2+hzt+lt^2}\right\|_2\le n\right\}.
\end{equation}
\begin{lemma}[Compact convex local support body]\label{lem:supportCompact}
$K_w$ is nonempty, convex and compact. For any fixed $u<1$ the union $\bigcup_{0\le w\le u}K_w$ is bounded and the graph $\{(w,h,l):(h,l)\in K_w\}$ is Borel.
\end{lemma}
\begin{proof}
The point $(0,0)$ is feasible: the frequency supremum then reduces to the scalar norm $n$. Each fixed-frequency condition is the inverse image of a Euclidean ball under an affine map in $(h,l)$, giving closedness and convexity. Choosing $(z,t)=(0,1)$ bounds $|l|\le \sqrt e\,n$. Choosing $(z,t)=(1,1),(-1,1)$ bounds both $|p+h+l|$ and $|p-h+l|$ by $e n$, hence $0\le h\le e n$. These bounds are uniform on $[0,u]$. The graph is the intersection of closed sets defined by continuous inequalities indexed by the fixed frequencies $(z,t)$, and is therefore closed (in the bounded cylinder) and Borel.
\end{proof}
\begin{lemma}[Analytic radial frequency elimination]\label{lem:radial}
For $(z,t)=\sqrt{s}(\cos\theta,\sin\theta)$ define
\[\alpha=\cos\theta-qph\sin\theta,\qquad
\beta=p\cos^2\theta+h\sin\theta\cos\theta+l\sin^2\theta.
\]
The defining condition of $K_w$ is equivalent to
\[
\max_\theta\max_{1\le s\le2}e^{-s/2}\sqrt{s\alpha^2+s^2\beta^2}\le n.
\]
When $\beta\neq0$, the unique positive radial maximizer is
\[
\boxed{s_*(\alpha,\beta)=\frac{2\beta^2-\alpha^2+\sqrt{\alpha^4+4\beta^4}}{2\beta^2}\in[1,2].}
\]
For $\beta=0,\alpha\neq0$, it is $1$; for $\alpha=0,\beta\neq0$, it is $2$.
\end{lemma}
\begin{proof}
With $s=z^2+t^2$, the squared expression equals $e^{-s}(s\alpha^2+s^2\beta^2)$. Its derivative is $e^{-s}[\alpha^2(1-s)+\beta^2(2s-s^2)]$. The unique positive root lies between $1$ and $2$ and has the displayed form.
\end{proof}

\subsection{An abstract support-flow lemma}
Let $[0,u]$ be finite, let $a,b$ be bounded measurable functions with $b>0$, and let $K_w\subset[0,\infty)\times\R$ be a measurable family of nonempty compact sets with uniformly bounded coordinates. Put
\[S(w,\lambda)=\max_{(h,l)\in K_w}(h+\lambda l).\]
Consider measurable selections $(h,l)\in K_w$ and positive absolutely continuous states $g$ with
\[g'=g(a-bl),\qquad g(u)=1,\qquad J(g,h)=\int_0^u bgh\,dw.\]
\begin{theorem}[Exact scalar support flow and optimality gap]\label{thm:flow}
The Carath\'eodory IVP
\begin{equation}\label{eq:ivp}
\Lambda'=bS(w,\Lambda)-a\Lambda,\qquad \Lambda(0)=0
\end{equation}
has a unique absolutely continuous solution on $[0,u]$, and
\[\boxed{\sup J(g,h)=\Lambda(u).}\]
An optimal measurable control exists. Moreover, for \emph{every} feasible control,
\begin{equation}\label{eq:gap}
\boxed{\Lambda(u)-J(g,h)=\int_0^u bg\big(S(w,\Lambda)-h-\Lambda l\big)dw\ge0.}
\end{equation}
Consequently, feasible controls are optimal exactly when
$h(w)+\Lambda(w)l(w)=S(w,\Lambda(w))$ a.e.
\end{theorem}
\begin{proof}
The support function $S$ is measurable in $w$, uniformly Lipschitz in $\lambda$ and of at most linear growth. Uniform Lipschitz continuity in the second argument and bounded measurable coefficients give unique global Carath\'eodory solvability~\cite{CoddingtonLevinson1955}. For any feasible state,
\[
(\Lambda g)'=g\big(bS-a\Lambda+\Lambda(a-bl)\big)
=bg(S-\Lambda l)\ge bgh.
\]
Integrating and using $\Lambda(0)=0$, $g(u)=1$ proves \eqref{eq:gap} and the upper bound. A measurable maximizing selection $(h_*,l_*)\in\arg\max_{K_w}(h+\Lambda l)$ exists by the measurable maximum theorem~\cite{RockafellarWets1998}. Choose
\[g_*(w)=\exp\left(-\int_w^u (a(s)-b(s)l_*(s))ds\right)>0.\]
It satisfies the state equation and terminal condition, and makes the integrand in \eqref{eq:gap} vanish. Hence the bound is attained. Since $bg>0$, vanishing of the gap is also necessary for optimality.
\end{proof}

\subsection{The shear control as a scalar support flow}
In the full-frequency control cone above set
\[h=\frac{j}{gR},\qquad l=p-\frac{g'}{gR}.
\]
The full-frequency cone is then exactly $(h,l)\in K_w$ from \eqref{eq:K}, with
\[g'=gR(p-l),\qquad j=gRh,\qquad g(u)=1.\]
\begin{corollary}[Support-flow reduction for Gaussian shear]\label{cor:shearSupportFlow}
Let $B(u)$ denote the absolutely continuous convex-control optimum. Then, without any numerical discretization,
\begin{equation}\label{eq:supportFlow}
\boxed{B(u)=\Lambda(u),\qquad
\Lambda'=R(w)\big[S(w,\Lambda)-p(w)\Lambda\big],\qquad
\Lambda(0)=0.}
\end{equation}
The supremum $B(u)$ is attained. Optimal controls are characterized pointwise by exposed support faces, and all their optimality deficits obey \eqref{eq:gap} with $b=R$.
\end{corollary}
\begin{proof}
Substitute $a=Rp$, $b=R$ into Theorem \ref{thm:flow}; the change of variables is exact.
\end{proof}
By Theorem~\ref{thm:control}, the shear plateau threshold for
\[
N(0,I_2),\qquad
N\left(\binom a{ab/2},\begin{pmatrix}1&b\\b&1+b^2\end{pmatrix}\right)
\]
is $b_c(a)=2\Lambda(u(a))$, with
\[a=\frac{2u(1+u^2)}{\sqrt{1-u^4}}.
\]

\begin{corollary}[Monotonicity and a finite large-translation limit]\label{cor:blimit}
The shear threshold $b_c(a)$ is nondecreasing in $a>0$ and has a
finite positive limit $b_\infty=\lim_{a\to\infty}b_c(a)\in(0,2]$.
This statement does not identify the limit or assert a complete
large-translation asymptotic expansion.
\end{corollary}
\begin{proof}
For every $0\le w<1$, the control $(h,l)=(0,p(w))$ is in $K_w$:
indeed, writing $s=z^2+t^2$ gives
\[
 e^{-s}\big[z^2+p(w)^2s^2\big]
 \le e^{-s}\big[s+p(w)^2s^2\big]\le n(w)^2.
\]
Hence $S(w,\lambda)\ge p(w)\lambda$ for all $\lambda$, and the
support-flow equation yields $\Lambda'(w)\ge0$ almost everywhere.
The bound $B(u)=\Lambda(u)\le u$ follows independently from
\eqref{eq:halfupper}, while the small-shear construction implies
$B(u)>0$ for every $u>0$. Consequently the increasing function
$B(u)$ has a limit in $(0,1]$ as $u\uparrow1$. The relation
$b_c(a)=2B(u(a))$ and the strict increase $u(a)\uparrow1$ prove
both assertions.
\end{proof}

\subsection{A quadratic calibration}
Define
\[
Z(w)=1+2w^2-w^4,\quad
\chi(w)=\frac{1+w^4}{Z(w)},\quad
\eta(w)=2p(w)(1-w^2),\quad
h_{\mathrm{cal}}(w)=\frac{\chi(w)\eta(w)}{2w}.
\]
The calibration profile $h_{\mathrm{cal}}=\chi\eta/(2w)$ is distinct from the full-contact construction $h_{\mathrm{ct}}=\sqrt{\chi}$ used earlier: their small-$w$ expansions start with $1-3w^2$ and $1-w^2$, respectively. At the scalar contact frequency the transverse Hessian condition above is the necessary local inequality
\begin{equation}\label{eq:hessian}
h^2\le\chi(1-\eta l).
\end{equation}
Relaxing the full Fourier body $K_w$ to this parabola gives, for $\lambda>0$, the exact elementary support bound
\[
S(w,\lambda)\le S_H(w,\lambda):=\frac{\lambda}{\eta}+\frac{\chi\eta}{4\lambda},\qquad
h_{H,\lambda}=\frac{\chi\eta}{2\lambda}.
\]
A direct algebraic identity then reads
\begin{equation}\label{eq:calibration}
\boxed{R(w)\big[S_H(w,w)-p(w)w\big]=1.}
\end{equation}
Thus $U(w)=w$ is an exact solution of the Hessian-relaxed scalar support flow, and an explicit supersolution of the full flow.
\begin{theorem}[Exact quadratic deficit; Hessian gap plus support mismatch]\label{thm:quadratic}
For every admissible shear control and every $0<u<1$,
\begin{align}
u-\int_0^u j(w)dw&=\int_0^u gR\big[S_H(w,w)-h-wl\big]dw\nonumber\\
&=\int_0^u\frac{gRw}{\chi\eta}
\left[(h-h_{\mathrm{cal}})^2+\chi(1-\eta l)-h^2\right]dw\ge0.\label{eq:quadratic}
\end{align}
Both terms in the bracket are nonnegative; the factor $w/(\chi\eta)$ extends continuously to $w=0$ with value $1/2$.
\end{theorem}
\begin{proof}
Since $g'=gR(p-l)$ and $j=gRh$,
\[(wg)'-j=g\big[1+wR(p-l)-Rh\big]
=gR\big[S_H(w,w)-h-wl\big]
\]
by \eqref{eq:calibration}. Integration from zero to $u$ gives the first equality because $g(u)=1$. Complete the square:
\[
S_H(w,w)-h-wl
=\frac{w}{\chi\eta}\big[(h-h_{\mathrm{cal}})^2+\chi(1-\eta l)-h^2\big].
\]
The last summand is nonnegative by \eqref{eq:hessian}; the expression is continuous by its limit at the origin.
\end{proof}
\begin{proposition}[Nonasymptotic static support-gap sandwich]\label{prop:sandwich}
Define the pointwise Fourier--Hessian support gap
\[
 \Delta(w)=S_H(w,w)-S(w,w)\ge0,\qquad
 \Gamma(u)=\int_0^u R(w)\Delta(w)\,dw.
\]
For every fixed $0<u_0<1$ set
\[
 C_{u_0}=\sup_{0\le w\le u_0}
 R(w)\big(p(w)+\sqrt e\,n(w)\big)<\infty.
\]
Then for every $0<u\le u_0$,
\[
 \boxed{e^{-C_{u_0}u}\Gamma(u)\ \le\ u-B(u)\ \le\
 e^{C_{u_0}u}\Gamma(u).}
\]
In particular, the full variational loss and the integrated static support gap are equivalent to relative error $O(u)$ as $u\downarrow0$. This comparison does not assume a pointwise asymptotic for $\Delta$.
\end{proposition}
\begin{proof}
For any admissible control, the support inequality $h+wl\le S(w,w)$ and Theorem~\ref{thm:quadratic} give
\[
 u-\int_0^u j\ge\int_0^u g(w)R(w)\Delta(w)\,dw.
\]
Since $g'=gR(p-l)$ and $g(u)=1$, the uniform support-body bound $|l|\le\sqrt e\,n$ gives $|\log g(w)|\le C_{u_0}u$ throughout $[0,u]$. Consequently the displayed integral is at least $e^{-C_{u_0}u}\Gamma(u)$. Taking the infimum of the left-hand deficit proves the lower inequality.
For the upper inequality, take a measurable selection $(h_*,l_*)$ maximizing $h+wl$ over $K_w$, which exists by Lemma~\ref{lem:supportCompact} and the measurable maximum theorem~\cite{RockafellarWets1998}. Solve $g'=gR(p-l_*)$, $g(u)=1$, and put $j=gRh_*$. This is a full-frequency admissible control and its deficit equals $\int gR\Delta$. The same state bound makes it at most $e^{C_{u_0}u}\Gamma(u)$. Since $B(u)$ is the maximum feasible payoff, its deficit is no greater than this one.
\end{proof}
\begin{corollary}[Integrated fifth-order static gap]\label{cor:integratedgap}
The fifth-order theorem implies
\[
 \Gamma(u)=\frac25u^5+o(u^5),\qquad u\downarrow0.
\]
The implication uses the proven dynamic fifth-order asymptotic; it does \emph{not} independently establish the stronger pointwise conjecture $\Delta(w)=2w^4+o(w^4)$.
\end{corollary}
\begin{proof}
By Proposition~\ref{prop:sandwich}, $\Gamma(u)$ and $u-B(u)$ differ by a multiplicative factor between $e^{-C_{u_0}u}$ and $e^{C_{u_0}u}$. Apply Theorem~\ref{thm:main}.
\end{proof}

\begin{corollary}[Strict Hessian--Fourier separation]\label{cor:hessianStrict}
For every $0<u<1$, the control optimum satisfies $B(u)<u$.
\end{corollary}
\begin{proof}
The support-flow theorem assures attainment of $B(u)$. If $B(u)=u$, Theorem \ref{thm:quadratic} forces $h=h_{\mathrm{cal}}$ and saturation of \eqref{eq:hessian} almost everywhere. These equations uniquely give
\[
h=\frac{(1+w^4)\sqrt{1-w^4}}{(1+w^2)Z},\qquad
l=\frac{2w}{Z\sqrt{1-w^4}}.
\]
But the transverse-frequency expansion in the proof of Theorem~\ref{thm:strict} already calculates a strictly positive cubic term in the squared full-frequency objective along a transverse perturbation at the scalar contact, for every $0<w<1$. The forced pair is therefore not in $K_w$ on a set of positive measure, a contradiction. Notice that the needed attainment was established directly in the control problem, so Gaussian metric properness is not required for this strict inequality.
\end{proof}

\begin{theorem}[Persistent support deficit and a strict asymptotic shear ceiling]\label{thm:persistentdeficit}
Let $X(w)=w(1+w^2)e^{-w^2/2}$ and $\Lambda(w)=B(w)$ be the
support-flow solution of Corollary~\ref{cor:shearSupportFlow}. Then
\[
\mathcal E(w)=\frac{w^2-\Lambda(w)^2}{X(w)},\qquad 0<w<1,
\]
is nondecreasing. More precisely, at almost every $w\in(0,1)$,
\begin{equation}\label{eq:persistentdeficit}
\boxed{\quad\mathcal E'(w)=
 \frac{2R(w)\Lambda(w)}{X(w)}
 \bigl[S_H(w,\Lambda(w))-S(w,\Lambda(w))\bigr]\ge0.\quad}
\end{equation}
For $0<v<u<1$ this yields the quantitative estimate
\[
\Lambda(u)^2\le u^2-\frac{X(u)}{X(v)}
 \bigl[v^2-\Lambda(v)^2\bigr].
\]
In particular, the finite limiting threshold from
Corollary~\ref{cor:blimit} satisfies
\[
\boxed{\quad 0<b_\infty=\lim_{a\to\infty}b_c(a)<2.\quad}
\]
The theorem does not claim an elementary closed form for $b_\infty$.
\end{theorem}
\begin{proof}
By Corollary~\ref{cor:blimit}, $\Lambda(w)>0$ for $0<w<1$; by Theorem~\ref{thm:flow} it is absolutely continuous on every $[0,u]$, $u<1$. The Hessian-relaxed support is
$S_H(w,\lambda)=\lambda/\eta+\chi\eta/(4\lambda)$
for $\lambda>0$. Put $A=R(\eta^{-1}-p)$,
$C=R\chi\eta/4$ and $G=S_H-S\ge0$.
The exact support equation becomes
\[
\Lambda'=A\Lambda+C/\Lambda-RG(w,\Lambda).
\]
The calibration identity $R[S_H(w,w)-pw]=1$ shows that
$w'=Aw+C/w$. Hence for $F(w)=w^2-\Lambda(w)^2$,
\[
 F'=2AF+2R\Lambda G(w,\Lambda).
\]
Direct differentiation of the explicit functions gives
\[
2A=2R(\eta^{-1}-p)
=\frac{1+2w^2-w^4}{w(1+w^2)}=\frac{X'(w)}{X(w)}.
\]
Dividing the preceding linear identity by $X$ gives
\eqref{eq:persistentdeficit} and the quantitative inequality. Since $\Lambda(w)=w-\frac25w^5+o(w^5)$ as $w\downarrow0$, the ratio $F(w)/X(w)$ tends to zero. Thus integration from $0$ gives the exact positive identity
\[
 u^2-B(u)^2=X(u)\int_0^u\frac{2R(w)\Lambda(w)}{X(w)}\bigl[S_H(w,\Lambda(w))-S(w,\Lambda(w))\bigr]\,dw.
\]
By the independently established fifth-order asymptotic in
Theorem~\ref{thm:main}, we have
$\Lambda(v)=v-\frac25v^5+o(v^5)<v$ for every sufficiently small
$v>0$. Fixing any such $v$ gives $\mathcal E(v)>0$. Since $X(w)\to2e^{-1/2}>0$ as
$w\uparrow1$, it follows that
\[
 1-\Lambda(1^-)^2\ge
 \frac{2e^{-1/2}}{X(v)}[v^2-\Lambda(v)^2]>0.
\]
The limit exists and is positive by Corollary~\ref{cor:blimit};
$b_\infty=2\Lambda(1^-)$, yielding the strict ceiling.
\end{proof}

The calibration also explains the fifth-order constant: the Hessian supporting trajectory satisfies $h_{\mathrm{cal}}=1-3w^2+O(w^4)$, whereas the explicit full-Fourier admissible trajectory satisfies $h=1-w^2+O(w^4)$ and has Hessian slack $O(w^6)$. Its squared mismatch in \eqref{eq:quadratic} is $4w^4+O(w^6)$ with leading weight $1/2$, yielding an integrated deficit $2u^5/5+O(u^7)$. The matching optimality among all admissible controls still requires the separate upper-bound rigidity argument.

\section{Interpretation and unresolved contact geometry}
The two mechanisms developed in this article have distinct logical roles.
The global Fourier-contact and weak rigidity arguments fix the local
asymptotic coefficient; the exact support flow governs the finite and
large-translation geometry. Their coexistence is useful, but neither
mechanism should be mistaken for an unrestricted result about all Gaussian
couplings.
The flat shear interval is a statement about \emph{intrinsic Gaussian path lengths}. It does not turn the ordinary Fourier difference of endpoint laws into a max-product functional; the latter remains a different mathematical object. Nor does the control duality assert a new general theorem of optimal control: its role is to identify the precise support body forced by the Gaussian Fourier cone.

The support-flow equation is exact but retains a semi-infinite angular constraint through its support function. A global classification of its active oblique frequencies and a closed-form value of the large-translation shear threshold remain open. The limiting threshold is strictly smaller than $2$ by Theorem~\ref{thm:persistentdeficit}, although its exact value is not known. The endpoint asymptotic structure and additional contact equations are separate technical questions; no unsupported global single-contact theorem is needed for the main small-shift result here. The proofs of the displayed identities use the analytic Gaussian Fourier constraints, not numerical computations.

\paragraph{The scope of the threshold theory.}
The plateau theorem concerns the specific two-dimensional family \eqref{eq:overviewpair}, with both endpoints nondegenerate. The scalar parameter $a$ is a standardized location displacement, while $b$ is a regression shear. Neither parameter is a canonical correlation coefficient for an arbitrary Gaussian pair. The control body remains genuinely Fourier-dependent: replacing it by only its Hessian relaxation changes the optimum and removes the fifth-order obstruction. The global classification of all active oblique Fourier directions and the endpoint asymptotics for very large $a$ lie beyond the results proved here. These distinctions delimit the article's contribution without adding unproved statements.

\paragraph{Related manuscript.} The intrinsic geometry of Gaussian laws is developed in the companion manuscript~\cite{MartinevskiP21}. The exact support-flow and shear results above are proved within the present article.

\section*{AI-assisted preparation}
AI-based tools were used for language editing, symbolic and numerical cross-checks, and document organization. The author is solely responsible for the mathematical statements, proofs, attributions, and conclusions. Computational checks are supplementary and do not replace the analytic arguments.

\end{document}